\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype,xcolor}
\definecolor{ink}{RGB}{18,61,90}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage{fancyhdr}
\hypersetup{pdftitle={Primes represented by shifted squares in shorter averages}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Sg}{\mathfrak S}
\newcommand{\mass}{\mathcal M}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\ch}[2]{\left(\frac{#1}{#2}\right)}
\title{\bfseries Primes represented by shifted squares\\in shorter averages}
\hypersetup{pdfauthor={Sami Gashi}}
\author{Sami Gashi\\[-1pt]\small Independent Researcher \enspace$\cdot$\enspace
\href{https://orcid.org/0009-0001-8811-0399}{\small ORCID 0009-0001-8811-0399}}
\date{\small Research manuscript for review \enspace$\cdot$\enspace 1 January 2027}
\begin{document}
\maketitle
\vspace{-1.4em}
\begin{abstract}
We give a sieve deduction of a lower bound for primes of the form
$x^2+h$ for almost all $h\le H$ when $N^{0.385}\le H\le\sqrt N$,
where $N$ bounds the output. The coefficient in the logarithmically
weighted bound is $0.030$ times the singular series. At $N^{0.390}$
the coefficient becomes $0.160$. We also treat $(x^2+h)/4$ on odd
arguments for $h\equiv3\pmod8$. A marked prime starts a factorization
of the inclusion--exclusion divisor. This permits two marks in the
term that counts divisors near the square root. We enclose the
resulting integrals by integer arithmetic. The deduction uses the
factorable and bilinear estimates of Grimmelt, Merikoski, Pandey and
Pascadi and an automorphic kernel estimate of Grimmelt and Merikoski.
We give a restricted derivation of the smooth divisor estimate and
discuss two corrections to intermediate steps in the source proofs.
\end{abstract}

\section{Results and scope}

Let $\PP$ be the primes. For $h\ge1$ and $j=1,4$ put
\begin{equation}\label{series}
  \Sg_j(h)=\sqrt j\prod_{\ell>2}
       \left(1-\frac{\chi_h(\ell)}{\ell-1}\right),
  \qquad \chi_h(n)=\ch{-h}{n}\quad(n\text{ odd}).
\end{equation}
The product is over primes in increasing order, and the symbol is
Jacobi's. We use $j=4$ only for $h\equiv3\pmod8$. For $j=1$ the
local factor at $2$ is one. For $j=4$ we restrict $x$ to odd
integers, and then every output is odd. The factor two in
$\Sg_4$ accounts for this last restriction on the output.

\begin{table}[ht]
\centering
\caption{Shift exponents and lower coefficients. The last two columns
enclose the mass of the sieve weight before smoothing losses.}
\label{rows}
\begin{tabular}{@{}ccccc@{}}
\toprule
$\beta$ (output) & $2\beta$ (argument) & $\kappa$ &
Lower bound & Upper bound\\
\midrule
$0.385$ & $0.770$ & $0.030$ & $0.03569103$ & $0.03580834$\\
$0.387$ & $0.774$ & $0.080$ & $0.09303358$ & $0.09313670$\\
$0.390$ & $0.780$ & $0.160$ & $0.16381499$ & $0.16390263$\\
$0.400$ & $0.800$ & $0.320$ & $0.32693474$ & $0.32699970$\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Short averages]\label{main}
Take a row of Table~\ref{rows}. Use the estimates
\eqref{fac} and \eqref{bil} below, and the kernel bound
\eqref{kernel} of Appendix~\ref{spectral}.
Fix $A>0$, $B\ge0$, $0<a_0<a_1$ and $\epsilon>0$.
Write $L=\log X$, and suppose
\[
     X^{2\beta}\le H\le XL^B .
\]
For $j=1$ take all positive $h\le H$ and $\mathcal X_1=\Z$.
For $j=4$ take $h\le H$ positive with $h\equiv3\pmod8$ and
$\mathcal X_4=2\Z+1$. Outside a set of $O(H/L^A)$ of the indicated
shifts, every interval $I\subset[a_0X,a_1X]$ of length at least
$\epsilon X$ satisfies
\begin{equation}\label{interval}
  \#\{x\in I\cap\mathcal X_j:(x^2+h)/j\in\PP\}
    \ \ge\ \kappa\,\Sg_j(h)\frac{|I|}{2\sqrt j\,L}.
\end{equation}
The constant in the exceptional bound may depend on all the fixed
parameters. There is no squarefreeness condition on $h$.
\end{theorem}

\begin{corollary}[Output normalization]\label{weighted}
With the same inputs, for $N^\beta\le H\le\sqrt N$ and every fixed
$A>0$, all but $O_A(H/(\log N)^A)$ positive integers $h\le H$ satisfy
\begin{equation}\label{lambda}
 \sum_{\substack{x\ge1\\x^2+h\le N}}\Lambda(x^2+h)
 \ \ge\ \kappa\,\Sg_1(h)\sqrt{N-h}.
\end{equation}
Here $\Lambda$ denotes the von Mangoldt function.
\end{corollary}

\begin{proof}
We shall prove \eqref{interval} with any fixed coefficient below the
lower bound in Table~\ref{rows}, hence with $\kappa+0.0005$.
Use $X=\sqrt N$ and $I=[10^{-3}X,\sqrt{N-H}]$. Its length divided
by $\sqrt{N-h}$ is at least $0.999-o(1)$ uniformly. Each prime
counted contributes at least $\log N-2\log 1000$ to \eqref{lambda}.
The remaining terms are nonnegative, and
$0.999(\kappa+0.0005)>\kappa$ in every row.
\end{proof}

\begin{corollary}[Prime shifts]\label{prime-shift}
Under the same inputs let $X^{2\beta}\le P_0\le X$.
For all but $O_A(P_0/L^A)$ primes $P_0\le p<2P_0$ one has
\[
  \#\{X\le k<2X:k^2+k+p\in\PP\}
      \ge \kappa\,\Sg_4(4p-1)\frac{X}{2L}.
\]
\end{corollary}

\begin{proof}
Use $x=2k+1$, $h=4p-1$ and $H=8P_0$. The argument interval has
length $2X$, and the map from primes to shifts is injective.
\end{proof}

\paragraph{Comparison.}
Grimmelt, Merikoski, Pandey and Pascadi (GMPP)
\cite[Theorem 1.2 and footnote 1]{GMPP} give \eqref{lambda} with
coefficient $0.098$ for $N^{0.400}\le H\le N/2$ and describe an
unverified calculation with $(\beta,\kappa)=(0.391,0.0001953)$.
Our comparison is confined to $H\le\sqrt N$. The $0.390$ row
improves both parameters at the short end of their stated theorem.
The $0.385$ row shortens the average further at a smaller coefficient.
Restricting the exceptional bound at $N^{0.400}$ to its first
$N^{0.385}$ shifts would allow every one of these shifts to fail.
Zhou's mean-square theorem \cite[Theorem 1.2]{Zhou} in degree two
requires a shift range exceeding a root scale by a logarithmic
factor. Blanco-Chac\'on, McGuire and Robinson
\cite[Theorem 1.4]{BMR} estimate a mean square for $k^2+k+p$ with
$4p-1$ squarefree and the shift bound at least $X^2/(\log X)^C$
for arguments up to $X$. These comparisons imply no priority claim.

\paragraph{Dependencies.}
The arithmetic model and the basic factorization of sieve divisors
are due to GMPP \cite[Definition 1 and Lemmas 9.3--9.5]{GMPP}.
We start the factorization with a specified prime, keep two such
primes in a smooth divisor sum, and remove a further class of pairs
by a bilinear estimate. We give the precise arithmetic inputs in
Section~\ref{inputs}. Appendix~\ref{factorable} addresses a support
issue in the proof of \eqref{fac}. Appendix~\ref{spectral} derives
the part of \cite[Proposition 2.3]{GMPP} needed here directly from
\cite[Theorem 8.1]{kernelpaper}, including an adjustment to the
common-zero argument of \cite[\S4]{forms}. The other parts of the
external proofs are taken as cited. The result concerns typical
shifts at each scale. In particular it supplies no bound for an
individual prescribed shift, a fixed row of a prime-pair problem,
or iteration to infinite depth.

\section{A lower weight}\label{minorant}

Fix one row. In a smooth piece of the count the square $x^2$ has
size $Y\asymp X^2$, and $Y/8\le q=(x^2+h)/j<Y$. For a factor $d$
write $|d|_Y=\log d/\log Y$. Use the parameters
\begin{align*}
 \nu_0&=\tfrac12-\beta,&
 v&=\nu_0+10^{-4},&
 w&=\tfrac14-v/2,\\
 z&=w-v,&
 u&=2w-10^{-4},&
 b&=\tfrac12-2v .
\end{align*}
Let $V,W,Z,U$ denote $Y$ to the corresponding lower-case powers.
The relevant bands of logarithmic sizes are
\[
 G=[z,v),\quad C=(w,u),\quad S=(w,b),\quad
 J=[z,w/2),\quad E=G\cup(w,\infty).
\]
In each row
\begin{equation}\label{bands}
 0<z<w/2<v<w<b<u,\qquad 2z>v,\qquad 2w>u,\qquad 1-2b>u.
\end{equation}
Choose a smooth $\Psi_Y$ with $0\le\Psi_Y\le1$, equal to one on
$[U,\sqrt Y]$ and zero outside $[U/2,2\sqrt Y]$. Take the product of
fixed lower and upper cutoffs in $d/U$ and $d/\sqrt Y$, respectively.
Write
\[
 D(q)=\sum_{d\mid q}\Psi_Y(d),\qquad A(g)=1-g+\binom g2 .
\]
For squarefree $q$ with all prime sizes in $E$ and at most one in
$J$, let $g,c,s$ count its primes in $G,C,S$, respectively. Define
\begin{equation}\label{weight}
 M(q)= A(g)(1-c-D(q))-\binom g3+(1-g)\binom s2 .
\end{equation}
Set $M(q)=0$ otherwise. We need the weight only on $[Y/8,Y)$,
where it is bounded absolutely since every retained factor is
at least $Y^z$.

\begin{lemma}\label{point}
For large enough $Y$ and $Y/8\le q<Y$, $M(q)\le\ind_{\PP}(q)$.
\end{lemma}
\begin{proof}
For $g\ge1$ we have $A(g)\ge0$ and
$A(g)-\binom g3=-\binom{g-1}3$. The rest is nonpositive.
For $g=0$ a prime has weight one. On a retained composite with
$s\le1$, either $c\ge1$ or the least prime divisor lies in
$[U,\sqrt Y]$, so $c+D(q)\ge1$.

Suppose $g=0$ and $s\ge2$. A pair from $S$ has product above
$Y^{2w}$ and complementary divisor at least $Y^{1-2b}/8$.
Both exceed $U$ by \eqref{bands}. The smaller divisor contributes
one to $D(q)$. Distinct pairs of primes on a squarefree integer
give distinct smaller divisors unless the pairs are complementary.
This exception requires precisely four prime factors, all from $S$.
There are then three divisions and $1-4-3+6=0$ bounds the weight
from above. In every other case $D(q)\ge\binom s2$ and $c\ge2$.
\end{proof}

The gap $G$ lies below the interval where a bilinear estimate is
available. A single marked prime from $G$ will be a starting factor.
Two primes from its lower part $J$ already have product in the
bilinear interval, by \eqref{bands}. These are the two uses of the
cut at $w/2$.

\section{Comparisons on multiples and products}\label{inputs}

Let $P=\sqrt Y$. Fix a nonzero nonnegative $f\in C_c^\infty((1/2,1))$
and put
\[
 I_f=\int_0^\infty f(t^2)\,dt,\quad
 \eta=5\cdot10^{-6},\quad R=Y^{\eta/100},\quad H=Y^{1/2-\nu}.
\]
We have $-o(1)\le\nu\le\nu_0+o(1)$, which allows all the fixed
scale changes in the proof. Write $e_r(t)=\exp(2\pi i t/r)$ and
\[
 K_r(k)=\frac1r\sum_{\alpha\bmod r}^{*}
          \sum_{y\bmod r} e_r\bigl(\alpha(y^2-k)\bigr).
\]
The star restricts to units. Grouping additive characters by their
exact conductor gives
\[
 \rho_h(d):=\#\{y\bmod d:y^2+h\equiv0\pmod d\}
       =\sum_{r\mid d}K_r(-h).
\]
Thus $K_r$ is multiplicative in $r$ and, for odd squarefree $r$,
$K_r(-h)=\chi_h(r)$. Also $K_2(k)=0$.

Take arbitrary coefficients $|\gamma_h|\le1$, supported on the
indicated shifts. In the notation of \cite[Definition 1]{GMPP}, put
\begin{align*}
 a_m&=\sum_{x\ge1}\gamma_{m-x^2}f(x^2/Y),\\
 b_m&=\sum_{h<m}\gamma_h\frac{f((m-h)/Y)}{2\sqrt{m-h}}
                        \sum_{r\le R}K_r(m-h),\qquad w_m=a_m-b_m .
\end{align*}
The index $x$ counts a positive root just once.
Write $F\preccurlyeq G$ for $|F|\ll_\epsilon Y^\epsilon G$ for
each fixed $\epsilon>0$, and $d\sim D$ for $D\le d<2D$.
Divisor-bounded coefficients in what follows are bounded by a
fixed power of the divisor function, up to a fixed constant.
Such losses cost $Y^{o(1)}$ on the ranges in use.

\subsection{The four estimates}

For our parameters $Y^\eta<H\le Y^{1/2+o(1)}$.
We list the comparisons in the form in which they will be used.

\paragraph{Single moduli.}
\cite[Proposition 2.1]{GMPP} gives
\begin{equation}\label{single}
 \sum_{d\le Y^{1/2-\eta}}\mu^2(d)\left|\sum_n w_{dn}\right|
     \preccurlyeq H P R^{-1/2}.
\end{equation}

\paragraph{Products of two moduli.}
For separate divisor-bounded coefficients supported on squarefree
integers, \cite[Proposition 2.2]{GMPP} gives
\begin{equation}\label{fac}
 \sum_{\substack{d_i\sim D_i\\(d_1,d_2)=1}}
   \alpha_{d_1}\lambda_{d_2}\sum_n w_{d_1d_2n}
        \preccurlyeq H P R^{-1/2}
\end{equation}
when
\[
 D_1\le Y^{1/2-\nu-\eta},\qquad
 D_2\le Y^{3/8-3\nu/4-\eta},\qquad
 D_1^{5/2}D_2^3\le Y^{2-\eta}.
\]
We address the frequency cutoff used in its proof in
Appendix~\ref{factorable}.

\paragraph{Smooth divisor sums.}
For $\psi\in C_c^\infty((1,2))$ fixed and $1\le K\le Y^{0.74}$ we use
\begin{equation}\label{smooth}
 \sum_{d\le 2Y^{0.2302}}\left|
   \sum_{l,n}\mu^2(dl)\psi(dl/K)w_{dln}\right|
    \preccurlyeq H P R^{-1/2}.
\end{equation}
This is within the range $d\le Y^{1/4-\eta}$,
$K<Y^{1-\eta}$ of \cite[Proposition 2.3]{GMPP}.
Appendix~\ref{spectral} supplies a derivation on our shorter ranges.
The absolute value encloses the entire sum on $l,n$.

\paragraph{Bilinear sums.}
For $\nu\le 1/6-2\eta$, $M_0N_0=Y$, $M_0,N_0>1$ and
$Y^{\nu+\eta}<N_0<Y^{1/4-\nu/2-\eta}$, the estimate of
\cite[Proposition 2.4]{GMPP} is
\begin{equation}\label{bil}
 \sum_{m\sim M_0}\sum_n \alpha_m\lambda_n w_{mn}
       \preccurlyeq HP R^{-1/4}.
\end{equation}
Both coefficients are divisor bounded. Only $\lambda_n$ needs
squarefree support. In particular, in a Cauchy--Schwarz argument
which drops the large coefficient and extracts $n_0=(n,n')$ from
two copies $n=n_0n_1$, $n'=n_0n_2$, one can retain
$\mu^2(n_0n_1n_2)=1$ in positive majorants.
Off the diagonal $n_1n_2>1$, hence $n_1n_2$ is nonsquare as required
in \cite[\S\S7--8]{GMPP}.

\subsection{Two large sieve inequalities}

For $|\gamma_h|\le1$ and $T\ge1$, Heath-Brown's real character
estimate \cite[Corollary 4]{HB}, in the form of
\cite[Lemma 3.3]{GMPP}, gives for $T\le Y$
\begin{equation}\label{realLS}
 \sum_{\substack{r\sim T\\ r\text{ odd}}}
   \left|\sum_{h\le H}\gamma_h\chi_h(r)\right|
       \preccurlyeq H\sqrt T+T\sqrt H .
\end{equation}
Indeed choose the phases of the outer coefficients and absorb
$\ch{-1}{r}$. We also use the additive large sieve
\cite[Lemma 3.2]{GMPP}. For coefficients $z_n$ on an interval of
length $Q$ it bounds
\begin{equation}\label{addLS}
 \sum_{r\le 2T}\sum_{\alpha\bmod r}^{*}
     \left|\sum_n z_n e_r(\alpha n)\right|^2
       \ll (Q+T^2)\sum_n|z_n|^2 .
\end{equation}
The Fourier coefficients of $K_r$ have modulus at most
$(2/r)^{1/2}$. Squaring the complete quadratic sum and translating
one variable by $v$ leaves at most two classes with $r\mid 2v$.
Consequently the sum of squares of the coefficients is at most two.

Here is a useful proof of \eqref{single} which will also finish
the proof of \eqref{smooth}. On any squarefree modulus $m\ll Y^{0.74}$,
smooth summation over its multiples in $b$ gives, per shift,
\begin{equation}\label{zero}
 \frac{P I_f}{m}\sum_{\substack{r\mid m\\r\le R\\r\ {\rm odd}}}
                         \chi_h(r)
\end{equation}
up to an error smaller than every fixed power of $Y^{-1}$.
Every primitive frequency averages to zero unless $r\mid m$, and
the period is at most $mR$ in a smooth variable of length $Y$.
Poisson summation and repeated integration by parts give the stated
error. The corresponding root mean is $P I_f\rho_h(m)/m$,
which adds just the odd divisors above $R$. Against arbitrary
modulus weights $\ll Y^{o(1)}$, grouping multiples of $r$ costs
$\ll Y^{o(1)}/r$ from the factor $1/m$. Thus by \eqref{realLS}
the difference for $r\sim T$, $r>R$, is
\begin{equation}\label{roottail}
  \preccurlyeq P(H/\sqrt T+\sqrt H).
\end{equation}
This sums to the required bound. For $m\le Y^{1/2-\eta}$ Poisson
summation on each root progression in $x$ gives the root mean
itself up to arbitrary power savings, proving \eqref{single} by
duality.

\subsection{Division by four}\label{divide}

Write $(A_q,B_q)=(a_q,b_q)$ when $j=1$ and
$(A_q,B_q)=\ind_{q\ {\rm odd}}(a_{4q},b_{4q})$ when $j=4$.
Set $E_q=A_q-B_q$. In the divided case, for odd squarefree $d$,
\[
 \sum_{q:\,d\mid q}A_q=\sum_{m:\,2d\mid m}a_m .
\]
Indeed $x^2+h$ even forces $x$ odd, and then $x^2+h\equiv4\pmod8$.
For the model, the zero frequencies on the right and left are,
respectively,
\begin{align*}
 &\frac{P I_f}{2d}\sum_{\substack{r\mid d\\r\le R}}K_r(-h),\\
 &\frac{P I_f}{8d}\sum_{i=0}^3 c_i
              \sum_{\substack{r\mid d\\2^i r\le R}}K_r(-h),
        \qquad(c_0,c_1,c_2,c_3)=(1,0,1,2).
\end{align*}
The left progression has $4q-h\equiv1\pmod8$, and the root counts
at $1,2,4,8$ are $1,1,2,4$. The period for either calculation is at
most $8dR$, so for $d\ll Y^{0.74}$ the Poisson errors are negligible.
Since $\sum c_i=4$, only $R/8<r\le R$ can contribute to the
difference. Summing over $d$ with divisor-bounded multiplicities,
\eqref{roottail} gives $\preccurlyeq HP R^{-1/2}$.

In \eqref{single}, \eqref{fac}, \eqref{smooth} this permits the use
of $E$ at odd moduli by including a factor $2$ in the modulus,
the first modulus, or the outer divisor, respectively. In
\eqref{smooth} the condition $\mu^2(2dl)$ also forces $l$ odd.
For \eqref{bil} put the factor $4$ into the large variable and
restrict both original factors to odd numbers. A small variable in
$[V,W]$ then gives $N_0$ comparable to it on every active dyadic
block. At $\nu=\nu_0$ the lower and upper exponent margins after
charging $\eta$ are $0.000095$ and $0.000045$. This leaves room for
all fixed ratios and the $o(1)$ in $\nu$.

\subsection{Weights supported on multiples of squares}\label{squares}

Let $a(q)\ll Y^{o(1)}$ vanish unless $q\in[Y/8,Y)$ and $r^2\mid q$
for some $r>Y^\xi$, with $\xi>0$ fixed. In the actual sum, for
$r\le\sqrt H$ each root allows $O(H/r^2+1)$ shifts. For
$r>\sqrt H$ the spacing between squares gives $|A_q|\ll1+H/P$.
Hence
\begin{equation}\label{sqreal}
 \sum_q |a(q)A_q|\preccurlyeq PH Y^{-\xi}+Y/\sqrt H.
\end{equation}
This saves a power since $H\ge Y^{0.385-o(1)}$.

For the signed sum with $B_q$ put $F(v)=f(v/Y)/(2\sqrt v)$,
extended by zero. Replacing $F(jq-h)$ by $F(jq)$ costs
$\preccurlyeq H^2R^{3/2}/P$ since $F'\ll Y^{-3/2}$ and
$|K_r|\le\sqrt{2r}$. Keep any parity restriction in $a(q)$.
On $r\sim T$, Cauchy--Schwarz over the reduced fractions and
two applications of \eqref{addLS} now bound the sum by
\begin{equation}\label{double}
 \ll T^{-1/2}\big((H+T^2)H\big)^{1/2}
       \left(\frac{Y+T^2}{Y}\sum_q|a(q)|^2\right)^{1/2}.
\end{equation}
Multiplication of a rational frequency by $j$ has at most $j$
preimages modulo one. Here $R^2=o(H)$ and
$\sum_q|a(q)|^2\le Y^{1-\xi+o(1)}$, by counting square multiples.
Thus the signed model sum also saves a fixed power. We shall apply
this estimate after reassembling the coefficient of each $q$.

In particular, to impose $(t,l)=1$ across a bilinear split, expand
$\sum_{a\mid t,\,a\mid l}\mu(a)$. Up to $a\le Y^{\eta/1000}$ the
conditions separate and \eqref{bil} saves $Y^{\eta/400}$ before
subpower losses. The sum of the omitted terms has divisor-bounded
coefficients supported on $a^2\mid q$, $a>Y^{\eta/1000}$.
Equations \eqref{sqreal} and \eqref{double} apply to that whole
coefficient. This step will be needed even when the original marks
are large, because $l$ can share a small prime with $t$.

\section{Transfer of the marked weight}\label{transfer}

\begin{proposition}\label{transferprop}
For some fixed $\sigma>0$, uniformly over the $\gamma_h$,
\[
      \sum_q M(q)E_q\ll HP Y^{-\sigma}.
\]
\end{proposition}

\begin{proof}
Write $\rho_Z(n)$ for the indicator that $n$ has no prime divisor
below $Z$. To avoid ambiguity with the root counts $\rho_h(d)$,
we use the subscript $Z$ only for this indicator in this section.
First impose only $\rho_Z(q)=1$, allowing primes in $[v,w]$ in
logarithmic size and any number in $J$. On this rough support,
failure of squarefreeness costs a power saving by
Section~\ref{squares}. Expand \eqref{weight}. A binomial coefficient
$\binom gm$ counts $m$ ordered, distinct marked primes of $G$ with
a factor $1/m!$, and likewise for $S$. On the unmarked factors use
\[
     \rho_Z(n)=\sum_{\substack{d\mid n\\P^+(d)<Z}}\mu(d),
\]
where $P^+(1)=1$ and $P^+$ is the largest prime factor.
In the divided case every variable in $q$ is odd, so the sieve
divisors omit $2$.

\paragraph{Separating constraints.}
When integer functions of two sets of variables are compared, we
use exact Fourier inversion. For $0\le a,b\le \lfloor Y\rfloor+1$
expand $\ind_{a<b}$ as the indicator of residues
$1,\ldots,\lfloor Y\rfloor+1$ at $b-a$ on a cyclic group of order
$\lceil5Y\rceil$. The geometric sum bounds its normalized nonzero
coefficients by $O(1/\min(k,\lceil5Y\rceil-k))$, so their absolute
sum is $O(\log Y)$. Including zero treats weak inequalities.
For empty remainders use $P^-(1)=\lfloor Y\rfloor+1$, where
$P^-$ denotes the smallest prime factor. The smooth factor is also
separable. With
\[
 \widehat\Psi_Y(\tau)=\int_0^\infty\Psi_Y(x)x^{-i\tau}\,\frac{dx}{x}
\]
we have $\widehat\Psi_Y(\tau)\ll_m(1+\log Y)(1+|\tau|)^{-m}$
for every fixed $m$ by integration by parts in $\log x$.
Mellin inversion of $\Psi_Y(xy)$ then leaves phases on $x$ and
$y$ at logarithmic cost.

\paragraph{Terms without $D$.}
The mark lists are at most three $G$ primes alone, one $C$ prime
with up to two $G$ primes, or two $S$ primes with up to one $G$
prime. Choose the first $G$ label as $r$, taking $r=1$ if absent.
Expand roughness on the remaining factor with divisor $d$.
When $rd\le V$, group the factors as follows.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Marks & Upper bounds for modulus or factors & Estimate\\
\midrule
Only $G$ & $V^3$ & \eqref{single}\\
$C$ alone & $UV$ & \eqref{single}\\
$C$ with one or two $G$ & $U,\ V^2$ & \eqref{fac}\\
Two $S$ with zero or one $G$ & $Y^bV,\ Y^b$ & \eqref{fac}\\
\bottomrule
\end{tabular}
\end{center}
In the third line put the $C$ prime alone on the first side.
In the last put $rd$ with the first $S$ prime. Thus the test
$rd\le V$ is internal to a coefficient. The coprimality in
\eqref{fac} keeps the two $S$ primes distinct. All multiplicities
are bounded by fixed divisor powers, since each choice amounts
to assigning divisors to a bounded number of labelled positions.

For clarity, $u+v=0.4999$ and $3v\le0.3453$.
For each of $(a_1,a_2)=(u,2v),(b+v,b)$ one checks
\[
 \begin{split}
  1/2-\nu_0-\eta-a_1&\ge0.000095,\\
  3/8-3\nu_0/4-\eta-a_2&\ge0.000195,\qquad
  5a_1/2+3a_2\le1.89915 .
 \end{split}
\]
These bounds follow by substitution at the two endpoints for $v$,
since the expressions are affine. They absorb dyadic subdivisions
and the factor two of Section~\ref{divide}.

For $rd>V$ append to $r$ the shortest increasing prefix $t'$ of the
prime factors of $d$ making $t=rt'>V$. With $d=t'e$ we have
\begin{equation}\label{prefix}
  V<t\le VZ=W,\qquad t/P^+(t')\le V,\qquad P^+(t')<P^-(e).
\end{equation}
The last appended prime belongs to $t'$ even when $r$ is larger
than every prime of $t'$. The first two tests are internal to the
small variable $t$, and the last separates as above. Put all other
marks, $e$ and the unrestricted quotient into the large variable.
An equality of marked primes on opposite sides forces a large
square, so it can be dropped at the cost of Section~\ref{squares}.
Now \eqref{bil} applies. Squarefree divisors and strict order
in \eqref{prefix} give precisely one prefix for each labelled term.

\paragraph{Terms containing $D$.}
There are now at most two $G$ marks. Assign each ordered mark to
the selected divisor or its complement, and let $R_1,R_2$ be the
products in the two groups. In particular the two assignments
with one mark on each side both occur with coefficient $1/2$ when
there are two marks. On squarefree outputs the resulting expression
uses exactly
\[
     q=R_1 k R_2 n,\qquad
     \Psi_Y(R_1 k)\rho_Z(k)\rho_Z(n).
\]
The error from repetitions on the rough support again has a large
square. Let $r$ be the first mark, or one if there are none.
First expand $\rho_Z(n)$ with divisor $d_2$.
For $rd_2>V$ use \eqref{prefix} on $d_2$ starting with $r$.
The factor $k$ remains rough. If $r\mid R_1$ the smooth weight
separates by Mellin inversion. All further tests are as in the
previous paragraph.

Suppose $rd_2\le V$. At this point insert
$\mu^2(R_1R_2 k d_2)$. Indeed $k$ is still rough and $d_2$ is
squarefree with every prime below $Z$. A new exclusion therefore
forces the square of a prime at least $Z$. Now expand $\rho_Z(k)$
with $k=d_1l$. The inserted factor becomes
\begin{equation}\label{muinsert}
       \mu^2(R_1R_2 d_1d_2l).
\end{equation}
In particular $d_1d_2$ is squarefree.

For $rd_1d_2>V$ sort the primes of $d_1d_2$ together, retaining
their labels $1,2$, and take the prefix in \eqref{prefix}. Write
\[
 d_i=t_i e_i,\quad t'=t_1t_2,\quad e=e_1e_2,\quad
 t=rt_1t_2,\quad q/t=(R_1R_2/r)e_1e_2l(n/d_2).
\]
The remaining branch test is $rt_2\le\lfloor V/e_2\rfloor$.
This and the order test in \eqref{prefix} are the two integer
comparisons across the split. In $\Psi_Y(R_1t_1e_1l)$ the small
part is $t_1$ times $r$ if assigned to $R_1$, and $t_1$ otherwise.
Keep the restrictions of \eqref{muinsert} internal to either side.
The prefix order prevents repeats between $t_1t_2$ and $e_1e_2$,
and the marks are above those primes. Repeated marks cost a large
square. There remains the cross condition $(t,l)=1$,
which is essential. Apply the truncated M\"obius sum of
Section~\ref{squares}. Its short terms now meet \eqref{bil},
and its reassembled remainder saves a power.

Finally let $rd_1d_2\le V$ and write $\delta_j=\sqrt j$.
The modulus used with \eqref{smooth} has
\begin{align*}
 d_0&=\delta_j R_1R_2d_1d_2\le 2V^2,\\
 d_0l&=\delta_j R_2d_2(R_1k)\le 4V^2\sqrt Y .
\end{align*}
Only one mark can remain in $R_1R_2/r$. Thus $2v\le0.2302$
and $2v+1/2\le0.7302$. These bounds explain the advantage of
putting $r$ in the initial test. The squarefree weight is precisely
$\mu^2(d_0l)$, with the parity convention of Section~\ref{divide}.
For a fixed $d_0$ all assignments of marks and of $d_1,d_2$
have divisor-bounded multiplicity.

To check the smooth test, partition $d_0l$ into $O(\log Y)$
multiplicative ranges with a fixed smooth bump supported inside
$(1,2)$ at scale $K$. One may take successive ratios $3/2$ and
normalize translates of a positive bump by their sum.
Mellin-invert $\Psi_Y(d_0l/(\delta_j R_2d_2))$. The phase of
$K/(\delta_j R_2d_2)$ goes into the outer coefficient. The inner
test is just the fixed bump times $x^{i\tau}$ at $x=d_0l/K$.
In particular no arbitrary coefficient on $l$ is required.

Here is a justification of uniformity in this last integral.
On the Fr\'echet space of smooth functions supported on the fixed
compact support of the bump, take the linear functionals given by
the signed outer sums in \eqref{smooth}, normalized by $HP R^{-1/4}$
and with outer coefficients of modulus at most one. For each fixed
test these functionals are bounded by \eqref{smooth}, uniformly
in the remaining parameters. Small bounded scales cause no problem
by finite summation. The uniform boundedness principle controls
the family by a constant times finitely many derivative seminorms.
The cost for the modulated bump is polynomial in $1+|\tau|$,
absorbed by the rapid Mellin decay. Outer divisor powers cost
$Y^{o(1)}$. Apply the division correction to the reassembled sum,
where the original support is in force.

\paragraph{Removing forbidden configurations.}
It remains to subtract the rough patterns containing a prime of
size in $[v,w]$ or two primes of sizes in $J$. Enumerate all ordered
prime lists on the rough support, with weight $1/m!$ for $m$ labels.
Their lengths are bounded by $1/z$. Partition each label by its
membership in the fixed bands, including the end points. For any
forbidden list use the first index in $[v,w]$ if one exists, and
otherwise the first pair of indices in $J$ in lexicographic order.
The index choice uses no ordering of prime values. The selected
prime or pair product is squarefree and lies in $[V,W]$ on distinct
lists, by \eqref{bands}. All coefficients now separate except
possibly for a smooth cutoff on a subset product and distinctness
of labels across sides. The two have already been treated. Applying
\eqref{bil} completes the proof, with only logarithmic costs and
fixed divisor powers in addition to the explicit truncation cost.
\end{proof}

\section{Evaluation of the signed model}\label{model}

Let $\mass$ be the integral of the limiting weight in
\eqref{weight} with respect to the measures
\begin{equation}\label{simplex}
 \sum_{m\ge1}\frac{1}{m!}
    \frac{dt_1\cdots dt_{m-1}}{t_1\cdots t_m},
 \qquad t_i\in E,\quad t_m=1-\sum_{i<m}t_i,\quad
              \#\{i:t_i\in J\}\le1 .
\end{equation}
The $m=1$ term is an atom of mass one. For the limiting weight,
$g,c,s$ count coordinates in the three bands and $D$ counts subsets
whose sum lies in $[u,1/2]$. Only finitely many $m$ occur.
Put $D_*=L^K$ with $K$ fixed and large, and set
\begin{equation}\label{short}
 \begin{split}
 T_D(h)&=\sum_{\substack{d\le D\\d\ {\rm odd}}}
                      \frac{\mu(d)\chi_h(d)}{\varphi(d)},\\
 B_1^*(h)&=T_{D_*}(h),\qquad
 B_4^*(h)=\tfrac12\sum_{i=0}^3 c_i T_{D_*/2^i}(h).
 \end{split}
\end{equation}

\begin{lemma}\label{modell}
For any $C_0>0$, if $K$ is sufficiently large in terms of $C_0$,
there is a real number $\mass_Y=\mass+o(1)$ independent of the
shift weights, such that
\begin{equation}\label{modelmain}
 \sum_q M(q)B_q=
  \frac{P I_f}{\sqrt j\log Y}\mass_Y
     \sum_h\gamma_h B_j^*(h)
       +O_{C_0}(HP L^{-C_0}).
\end{equation}
\end{lemma}

\begin{proof}
Freeze $F(jq-h)$ at $F(jq)$ as in Section~\ref{squares}.
Since $M$ is bounded, \eqref{double} applies with
$\sum_q|a(q)|^2\ll Y$, with no $Y^{o(1)}$ loss. Summing the
dyadic blocks above $D_*$ costs $O(HP/\sqrt{D_*})$.
For the remaining frequencies all the primes in a contributing
$q$ exceed $D_*$, so they are units modulo every relevant $r$.

We spell out the summation over the last prime. Use ordered labels
of length $m$ and fix the first $m-1$ primes, of product $t$.
On the support the last prime has size $\asymp Y/t$ and is at least
$Y^z$. The band tests cut its range into a bounded number of
intervals. On each, the smooth weight including $F$ has supremum
and total variation $O(1/P)$. This follows for each subset cutoff
from the two fixed transitions, and there are only boundedly many
subsets. By Siegel--Walfisz \cite[Theorem 11.5]{Kedlaya}, for every
fixed $C_1,C_2>0$,
\[
 \pi(y;r,a)=\frac{\operatorname{Li}(y)}{\varphi(r)}
       +O_{C_1,C_2}\bigl(y(\log y)^{-C_1}\bigr)
 \quad ((a,r)=1,\ r\le(\log y)^{C_2}).
\]
Partial summation therefore replaces the last-prime sum in each
unit class by its integral against $dy/(\varphi(r)\log y)$,
with error $O_{C_1,K}(P/(tL^{C_1}))$ after adjusting the exponents.
Over the other labels $\sum 1/t\ll1$ by the prime reciprocal
estimate on $[Y^z,Y]$. All the residue sums and $K_r$ at these
moduli cost at most fixed logarithmic powers. Repeated labels
may be included in this calculation at a power-saving cost.
Indeed there are $O(Y^{1-z})$ multiples of such squares, with
bounded label multiplicity and polylogarithmic frequency loss.

For an odd prime $\ell$, the unit mean of $K_\ell(jq-h)$ is
$-\chi_h(\ell)/(\ell-1)$, by removing the residue $q=0$ from a
complete sum. For powers $\ell^a$, $a\ge2$, summation over the
last digit of a unit kills every primitive frequency. For $j=1$
this also handles $2^a$, $a\ge2$, and $K_2=0$. For $j=4$ the
argument is $1\bmod8$ on odd $q$. The root counts modulo $2^a$
are four for every $a\ge3$, by the elementary square-root criterion
for odd residues. Hence the primitive means are $1,0,1,2$ and
then zero. For odd $r$ the parity of the last prime is automatic.
The Chinese remainder theorem now gives the total unit mean,
summed over $r\le D_*$, as $\sqrt j\,B_j^*(h)$.

All these means multiply a single common integral and remaining
prime sum. Write the latter exactly as $P I_f\mass_Y/(j\log Y)$.
To see its limit, change variables in the last integral to $v=ty$.
We have
\[
  \int F(jv)\,dv=P I_f/j,\qquad
  \frac{\log(v/t)}{\log Y}=1-\frac{\log t}{\log Y}
                                    +O(1/\log Y)
\]
on the support. The last logarithmic size is bounded away from
zero whenever it contributes. For $0<a<b\le1$,
$\sum_{Y^a\le p<Y^b}1/p\to\log(b/a)$ by the prime number theorem.
Thus the other prime sums with weights $1/p$ tend to the product
of the measures $dt_i/t_i$. One may approximate the integration
regions by boxes away from their boundary hyperplanes. The band
endpoints and the proper subset sums equal to $u$ or $1/2$ have
measure zero for $m\ge2$, and the smooth transition strips shrink
to those hyperplanes. The empty and full subsets have zero weight
in $D$. The singleton term gives exactly the limiting prime mass
one. This proves the limit in \eqref{simplex}. Keeping $\mass_Y$
intact in \eqref{modelmain} avoids needing a rate for this limit.
\end{proof}

\subsection{From a short series to the full product}

On all positive integers extend $\chi_h$ by the Kronecker character
$\ch{-4h}{\,\cdot\,}$. This is a nonprincipal real character
modulo $4h$, also when $h$ has a square factor. Define
\[
 L_o(h)=\sum_{n\ge1}\frac{\chi_h(n)}n,\qquad
 C_h=\prod_{\ell>2}
      \frac{1-\chi_h(\ell)/(\ell-1)}{1-\chi_h(\ell)/\ell}.
\]
The fixed-modulus prime number theorem in progressions implies
convergence of the prime-ordered Euler product for $L_o(h)$ at one,
by partial summation and passage from real arguments $s>1$.
In particular $L_o(h)>0$ and $\Sg_j(h)=\sqrt j C_h/L_o(h)$.
The factors of $C_h$ are positive and $1+O(\ell^{-2})$ uniformly,
so $C_h\asymp1$. Periodicity gives $L_o(h)\ll\log(2h)$ and hence
\begin{equation}\label{Slower}
      \Sg_j(h)\gg L^{-1}\qquad(1\le h\le H).
\end{equation}

\begin{lemma}\label{ratio}
For every $C_0>0$ and $K$ sufficiently large, uniformly for
$D_*/8\le D\le D_*$,
\begin{equation}\label{ratioeq}
 \frac1H\sum_{1\le h\le H}|T_D(h)L_o(h)-C_h|^2\ll_{C_0}L^{-C_0}.
\end{equation}
\end{lemma}
\begin{proof}
We use the P\'olya--Vinogradov bound
$\ll\sqrt m\log(2m)$ for an interval sum of a nonprincipal
character modulo $m$. For a primitive character this follows by
Fourier inversion from the Gauss sum of modulus $\sqrt m$ and
the geometric-series bound. If the conductor is $f_0\mid m$,
inclusion--exclusion over the extra primes costs
$2^{\omega(m/f_0)}\ll\sqrt{m/f_0}$, giving the same estimate.

The tail of $L_o(h)$ beyond $H^{3/4}$ is
$O(H^{-1/4}\log(2H))$ by partial summation.
In the mean square of the sum over $D<m,n\le H^{3/4}$, restricted
to odd indices, a nonsquare product $mn$ gives a nonprincipal
Jacobi character in $h$. Its total contribution after summing
over $m,n$ is
\[
 \ll H^{-1}\log(2H)
       \left(\sum_{n\le H^{3/4}}n^{-1/2}\right)^2
 \ll H^{-1/4}\log(2H).
\]
For square products write $m=ra^2,n=rb^2$ with $r$ squarefree.
Their contribution is
\[
 \ll\sum_{r\le D}\frac1{rD}+\sum_{r>D}\frac1{r^2}
 \ll\frac{\log(2D)}D .
\]
The multiplier $T_D$ is uniformly $O(\log(2D))$. Indeed,
\[
 \sum_{n\le D}\frac1{\varphi(n)}
 =\sum_{d\le D}\frac{\mu^2(d)}{d\varphi(d)}
                   \sum_{m\le D/d}\frac1m
 \ll \log(2D),
\]
since $\sum_d1/(d\varphi(d))$ converges.

Multiply the two series truncated at $D$. Through index $D$ the
coefficients equal those of $C_h$, whose local coefficient at
$\ell^a$ for $a\ge1$ is $-\chi_h(\ell)^a/(\ell^a(\ell-1))$.
The absolute sum of these multiplicative coefficients weighted by
the square root of their index converges uniformly. The omitted
tail of $C_h$ is therefore $O(D^{-1/2})$. For $D<n\le D^2$
the remaining finite product has coefficients multiplying
$\chi_h(n)$ of size
$\ll n^{-1}\sum_{d\mid n}d/\varphi(d)\ll_\eps n^{-1+\eps}$.
The square-pair estimate just given costs
$O_\eps(D^{-1+4\eps}\log(2D))$ in mean square. The nonsquares
cost $O_\eps(D^{2+4\eps}\log(2D)/H)$.
Taking $\eps=1/16$ and increasing $K$ proves \eqref{ratioeq}.
\end{proof}

\subsection{Completion of the interval bound}

Fix $A>0$. Use Lemmas~\ref{modell} and \ref{ratio} with
$C_0=A+6$ and the same sufficiently large $K$.
Since $C_h\asymp1$, Chebyshev's inequality at threshold $1/L$
and \eqref{short} give
\[
       B_j^*(h)/\Sg_j(h)=1+O(L^{-1})
\]
outside $O(H/L^{A+4})$ shifts, using at most four choices of $D$.
This relative estimate needs no uniform lower bound on a real
$L$-value.

Let $E(h)$ be the difference between the smoothed actual count
weighted by $M$ and $P I_f\mass_Y B_j^*(h)/(\sqrt j\log Y)$.
Proposition~\ref{transferprop} and Lemma~\ref{modell} hold for all
$|\gamma_h|\le1$. Taking $\gamma_h=\overline{E(h)}/|E(h)|$ for
nonzero errors and zero otherwise gives
$\sum_h|E(h)|\ll HP L^{-A-6}$ on the indicated shifts.
Markov's inequality at $P/L^3$, followed by \eqref{Slower}, gives
outside $O(H/L^A)$ shifts
\begin{equation}\label{smoothed}
 \sum_{x\in\mathcal X_j,\ x>0} f(x^2/Y)M((x^2+h)/j)
    =(\mass+o(1))\,\Sg_j(h)\frac{P I_f}{\sqrt j\log Y}.
\end{equation}
In the divided case every argument in the sum has odd output.
By Lemma~\ref{point} the left side is bounded above by the
smoothed prime count.

Partition $[a_0,a_1]$ into finitely many intervals with mesh
sufficiently small relative to $\epsilon$ and the desired loss.
In each cell choose a fixed scale $Y=cX^2$ such that its squared
arguments lie in $(Y/2,Y)$, possible since $a_0>0$.
Take $0\le f\le1$ smooth inside the cell in the squared variable
so that $P I_f$ captures any prescribed fraction below one of the
cell length in $x$. For each $I$ use just the cells strictly inside
$I/X$, losing at most two cell lengths apart from endpoints.
Their weights have disjoint supports. Take the union of the
exceptional sets of all the fixed cells before choosing $I$.
Since $\log Y=2L+O(1)$, this proves Theorem~\ref{main} for every
fixed coefficient below $\mass$, once the numerical bounds below
are established.

\section{Enclosing the sieve integral}\label{mass}

We describe an integer computation of the two bounds in
Table~\ref{rows}. It uses factor counts, so the divisor term can be
enclosed without subtracting large marked moments from each other.
Only this finite calculation is computer-assisted in the proof.

\subsection{Density recurrence}

Divide $E$ up to null sets into five bands
\[
      J,\quad G\setminus J,\quad S,\quad C\setminus S,\quad
      [u,\infty).
\]
Write them as $B_i$ in this order and use left-closed, right-open
representatives for integration. These conventions concern densities
almost everywhere. In the pointwise minorant the endpoint $w$
remains excluded. For a nonzero vector $p=(p_1,\ldots,p_5)$ of
nonnegative counts with $p_1\le1$, let $F_p$ be the convolution of
$p_i$ copies of $\ind_{B_i}(x)/x$ for each $i$, divided by
$\prod_i p_i!$. This normalization is the number of assignments of
labels in \eqref{simplex} divided by the factorial there.
Set $F_p(t)=0$ for $t\le0$. For $p=e_i$,
$F_p(t)=\ind_{B_i}(t)/t$ for $t>0$. Otherwise
\begin{equation}\label{recur}
 t F_p(t)=\sum_{i:\,p_i>0}\int_{B_i} F_{p-e_i}(t-x)\,dx.
\end{equation}
Indeed, write $t$ as the sum of all the coordinates and cancel
one denominator at a time. For a given band the number $p_i$ of
choices cancels the factorial ratio.

Put $g(p)=p_1+p_2$, $s(p)=p_3$, $c(p)=p_3+p_4$ and
\[
  Q(p)=A(g(p))(1-c(p))-\binom{g(p)}3+
                  (1-g(p))\binom{s(p)}2 .
\]
Then
\begin{align}
 \mass={}&\sum_p Q(p) F_p(1)\notag\\
 &-\sum_{\substack{p,p'\\p_1+p'_1\le1}}
      A(g(p)+g(p'))\int_u^{1/2} F_p(t)F_{p'}(1-t)\,dt .
       \label{convolution}
\end{align}
Both sides of the chosen divisor are nonempty. Choosing which
labels go to each side changes the denominator for the joint
profile from $\prod_i(p_i+p'_i)!$ to $\prod_i p_i!p'_i!$.
There is no additional factor of $1/2$, since the specified side
of logarithmic size below $1/2$ is already counted once.
Profiles with lower support endpoint at least one contribute zero,
including equality for convolutions of two or more factors. The
singleton in the last band contributes exactly one at $t=1$.

\subsection{Rational bounds}

Take $n=320000$ cells of width $1/n$ and let $Q_0=10^{12}$.
All the endpoints below one are grid vertices. Extend the last band
to $(n+1)/n$ for the computation at one. Store an integer lower
and upper bound in units of $1/Q_0$ on each cell. Off the support
use zero. For a singleton present in cell $k$, starting at $k/n$,
the bounds are
\[
   \left\lfloor\frac{Q_0 n}{k+1}\right\rfloor,\qquad
   \left\lceil\frac{Q_0 n}{k}\right\rceil .
\]
No positive cell here starts at zero. At one use the separate
singleton value just given.

Induct on the number of factors. At a vertex $k/n$ and for a band
$[a/n,d/n)$, sum the stored lower bounds of the parent $p-e_i$
on cells $k-d,\ldots,k-a-1$, treating indices outside the domain
as zero. Do the same for upper bounds. Sum over $i$ in
\eqref{recur}, then divide by $k$, rounding down for lower bounds
and up for upper bounds. This is exactly the factor $1/n$ from the
integral followed by division by $k/n$.
Between vertices the integral of each translated bounding step
function is affine, since the band width and endpoints are integral
numbers of cells. The sum divided by $t>0$ is a ratio of affine
functions with constant derivative sign. Thus the smaller lower
vertex bound and the greater upper vertex bound enclose the density
throughout the cell. For $F_p(1)$ use the vertex itself.

Complementary cells have indices $k$ and $n-1-k$ except on a null
set. In the second line of \eqref{convolution} all factors and
$A(g+g')$ are nonnegative. Use the upper product when subtracting
for a lower bound, and the lower product for an upper bound. In
the first line use the sign of $Q(p)$ to select the appropriate
endpoint. The denominator of the final bounds is $nQ_0^2$.
For $\beta=0.385$ the integer numerators are
\[
 11421130386051242320699875191,\qquad
 11458668512982953215184951213 .
\]
The other rows use the identical recursion. Table~\ref{rows}
rounds the fractions outwards to eight decimals. There are
$165,165,164,164$ nonempty profiles with lower support below one,
respectively. The four lower bounds all exceed $\kappa+0.0005$.
This completes the numerical step of Theorem~\ref{main}.

\subsection{Reproduction and limits of the checks}

The programs and integer outputs are archived with the research
notes \cite{archive}. From the repository root run the following
with Python 3.10 or later, with assertions enabled.
\begin{verbatim}
cd research/polynomial-primes/generalization
python audits/mass_check.py 320000
python scales_certificate.py
python scales_sanity.py
python audits/transfer_check.py
python audits/uniformity_check.py
\end{verbatim}
The first program implements \eqref{recur}--\eqref{convolution}.
The second independently propagates eleven marked moments with
zero or one label in $J$ on $80000$ cells. Its lower bounds rounded
down to six decimals are $0.031298,0.089254,0.160822,0.325707$.
Both calculations use integer arithmetic, and check the parameter
inequalities. The remaining programs test examples of the pointwise
inequality, prefix choices, both source corrections, the placement
of the common-divisor condition, and finite residue averages.
The archived transfer test changes $10654$ answers if the
cross-coprimality test is suppressed. The test counts individual
labelled terms on small artificial ranges, so this figure has no
asymptotic interpretation. The programs do not check the analytic
estimates.

\section{An affine family of prime shifts}\label{affine}

Here is an extension of Corollary~\ref{prime-shift} for varying
coefficients. Let $A_0,D,D'>0$ be fixed, let $X^{2\beta}\le P_0\le X$,
and take integers $a,B_0,C_0$ with $1\le |a|\le L^D$ and
$|B_0|\le X$. Define
\[
 Q_p(k)=k^2+B_0k+ap+C_0,\qquad \Delta=B_0^2-4C_0 .
\]
For odd $B_0$ take $j=4$, $h_p=4ap-\Delta$ and require $a+C_0$
odd. For even $B_0$ take $j=1$ and $h_p=ap-\Delta/4$.
Suppose $1\le h_p\le P_0 L^{D'}$ throughout the prime range
$P_0\le p<2P_0$. Then with the same inputs as Theorem~\ref{main}
all but $O(P_0/L^{A_0})$ of these primes satisfy
\[
  \#\{X\le k<2X: Q_p(k)\in\PP\}
       \ge \kappa\,\Sg_j(h_p)\frac{X}{2L}.
\]
Indeed, for odd $B_0$ take $x=2k+B_0$ in
$4Q_p(k)=x^2+h_p$, so $h_p\equiv3\pmod8$ and the interval length
is $2X$. If instead $a+C_0$ were even, every output at odd $p$
would be even. For even $B_0$ use $x=k+B_0/2$, with interval length
$X$. Both argument intervals lie in $[X/2,5X]$. Apply the theorem
with $H=P_0L^{D'}$ and exceptional exponent $A_0+D'+1$, using
injectivity of $p\mapsto h_p$.

For odd $\ell$ the averages of the individual local factors over
unit classes of $p\bmod\ell$ are
\[
 \begin{cases}
  1-\ch{\Delta}{\ell}/(\ell-1),&\ell\mid a,\\[2pt]
  1+\ch{\Delta}{\ell}/(\ell-1)^2,&\ell\nmid a .
 \end{cases}
\]
In the second case the complete affine character sum is zero and
deleting the class zero removes $\ch{\Delta}{\ell}$. Division by
four does not change an odd quadratic symbol. The factor at two is
$\sqrt j$. These are finite local identities. The result uses the
product for each shift and requires no exchange of an infinite
product with an average over primes.

\appendix
\section{The support in the factorable estimate}\label{factorable}

This appendix concerns \cite[(5.17) and Lemma 5.9]{GMPP}.
We use their local letters $g,b,b',u,m,n,n',\ell$ independently
of the bands in Section~\ref{minorant}. After renaming the frequency
$4\ell$, write $T_*=P|\ell|/(D_1D_2)$. A term can contain
\[
  \tfrac12 f\!\left(\left(\frac{n d_1gb}{P\ell}\right)^2\right),
  \qquad n\equiv2b'u\pmod{|\ell|}.
\]
Here $d_1/D_1\in[1/2,5/2]$ and $gb/D_2\in[1,2]$.
The implied lower cutoff is $T_* /(5\sqrt2)$.
The printed cutoff $T_*/4$ can exclude a term. For example take
\[
 \begin{gathered}
  P=H=4096,\quad D_1=512,\quad D_2=256,\quad d_1=994,\\
  g=1,\quad b=503,\quad b'=499,\quad
  \ell=2012,\quad u=250,\quad m=0,\quad n=12 .
 \end{gathered}
\]
Then $g^2bb'u^2\equiv m$, $2b'u\equiv n$ and $2bu\equiv0$
modulo $|\ell|$. The argument of $f$ is $2223081/4194304$,
strictly inside its allowed interval, while $n/T_*=96/503$.
A bump positive there exhibits the support problem.

One can see the same issue at arbitrarily large scales by taking
$D_1=Y^{0.39}$, $D_2=Y^{0.34}$, $H=P$, $g=1$, $d_1$ twice a
prime near $1.95 D_1/2$ and distinct primes $b,b'$ near $1.95D_2$,
where each ratio to its target tends to one. Set $\ell=4b$, and
choose $n$ the nearest multiple of four to $0.21T_*$. Then
$T_*\to\infty$. Solve $b'v'\equiv n/4\bmod b$ and set $u=2v'$.
The same congruences hold, and the argument tends to
$(0.21\cdot1.95^2)^2\in(1/2,1)$.

\paragraph{Enlarging the frequencies.}
Use $T_*/8\le |n|,|n'|\le4T_*$ for each frequency present.
In a block $|\ell|\sim L_0$ put
\[
  T=\frac{P L_0}{D_1D_2},\qquad B'=\frac{D_2}{g},\qquad
  M'=2Y^{2\eps}gL_0/D_1 .
\]
It suffices to allow $T/16\le|n|,|n'|\le16T$ and $|m|\le M'$.
The resulting counts in \cite[\S5.4]{GMPP} can be checked directly.
For each coprime pair $b,b'\sim B'$ impose
\[
 m\equiv g^2bb'u^2\pmod{|\ell|},
 \qquad n\equiv2b'u,\quad n'\equiv2bu\pmod{|\ell|}
\]
with either or both of the last two congruences present, or neither.
Count with the factor $1/\sqrt{L_0}$ and a further factor $L_0/T$
per frequency present. We suppress the common external prefactor
$YH^2g^{1/2}/(D_1^{1/2}D_2^3)$.

With neither frequency, put $c=(g^2bb',\ell)$.
For $m=0$ the root count is $c$ times the square root of the
largest square divisor of $|\ell|/c$. Summed on $\ell$ this is
$\preccurlyeq L_0$, by summing over $c\mid g^2bb'$ and using
$\sum_{n\le x}\sum_{a^2\mid n}a\ll x\log(2x)$.
For $m\ne0$ one needs $c\mid m$, and the number of roots is at most
$Y^{o(1)} c\sqrt{(m/c,|\ell|/c)}$. Summing over such $m$ costs
$\preccurlyeq M'$ by expansion over divisors of $|\ell|/c$.
The resulting bound is $\preccurlyeq (B')^2\sqrt{L_0}(1+M')$.

In the single and double frequency counts the divisibility tests
use respectively
\[
  \ell\mid g^2bn^2-4b'm,\qquad
  \ell\mid g^2nn'-4m .
\]
The integers on the right are nonzero. For $m=0$ this follows from
the lower cutoffs. Otherwise, in each ratio of the first term to
the second the absolute value is $\gg Y^{1/2-2\eps}/D_2$, using
$|n|\gg T$ and one remaining nonzero integer factor. This tends to
infinity for $D_2\le Y^{0.49}$ and $\eps<0.001$.
With just $n$ present the sum over $\ell,u$ costs
$\preccurlyeq (g^2bn^2,b')$ by the divisor bound and the linear
congruence. Summing $b'$ costs $\preccurlyeq B'$ by divisors.
There are $O(T)$ choices for $n$, giving the same bound as with
neither frequency. The case of $n'$ alone is symmetric.

With both frequencies the pair of linear congruences leaves at
most two choices of $u$ since $(b,b')=1$. We also have
$bn\equiv b'n'\pmod{|\ell|}$. Distinct reduced fractions $b/b'$
in this count are separated by $\gg L_0/((n,n')(B')^2)$.
Indeed their cross determinant is divisible by
$|\ell|/(\ell,n,n')$ by the two congruences for the pairs.
There are therefore $O(1+(n,n')(B')^2/L_0)$ choices.
Summing over the divisors $\ell$ and using
$\sum_{|n|,|n'|\asymp T}(n,n')\preccurlyeq T^2$ gives
\[
   \preccurlyeq\big((B')^2\sqrt{L_0}+L_0^{3/2}\big)(1+M').
\]
Restoring the common prefactor, using
$L_0\ll Y^\eps D_1D_2^2/(gH)$ and summing over $g\le2D_2$
bounds the four parts together by
\[
 \preccurlyeq Y^{1+5\eps}
   \left(H^{3/2}+H^{1/2}D_2^2+H^{1/2}D_1+
                        \frac{D_1D_2^2}{H^{1/2}}\right).
\]
This recovers the powers of \cite[Lemma 5.9]{GMPP} with the
enlarged support. In particular the cutoff error does not give a
counterexample to \eqref{fac}.

\section{The smooth divisor estimate in the required range}\label{spectral}

We prove \eqref{smooth} from the right-invariant kernel estimate of
Grimmelt and Merikoski. This avoids having to extend all of
\cite[Theorem 1.4]{forms} to arbitrary determinants. The ranges
$2Y^{0.2302}$ and $Y^{0.74}$ leave room to sum over square factors.

\subsection{The kernel input}

Use $\mathcal G=\SL(\mathbb R)$,
$\Gamma_d=\Gamma_0(d)\subset\SL(\Z)$, the subgroup with lower-left
entry divisible by $d$, and the usual fractional linear action on
the upper half-plane. For a compactly supported function $\Phi$ on
$\mathcal G$ set
\[
  \Delta_d\Phi(g_1,g_2)=
  \sum_{\gamma\in\Gamma_d}\Phi(g_1^{-1}\gamma g_2)
       -\frac{\int_{\mathcal G}\Phi(g)\,dg}
                     {\operatorname{vol}(\Gamma_d\backslash\mathcal G)}
\]
with consistent Haar measures. For a finite positive sum of point
masses $\alpha$ on $\mathcal G$ write
\[
 \mathcal K_d(\alpha;Z',R')=
  \iint \sum_{\gamma\in\Gamma_d}
  \frac{\ind_{\{u_{R'}(g_1^{-1}\gamma g_2)\le (Z')^2\}}}
       {\sqrt{1+u_{R'}(g_1^{-1}\gamma g_2)}}\,d\alpha(g_1)d\alpha(g_2),
\]
where
\[
 u_{R'}\begin{pmatrix}a&b\\c&d'\end{pmatrix}
       =\tfrac14(a^2+(b/R')^2+(cR')^2+(d')^2-2).
\]

We use the following specialization of
\cite[Definition 2 and Theorem 8.1]{kernelpaper}. Let
$\Phi(g)=\phi(x,y)$ for $g i=x+iy$.
Suppose $\phi$ is supported in
$[X',2X']\times[Y',2Y']$ with $X'/Y'>\delta$, where
$0<\delta<1$ is fixed, and satisfies
$\|\partial_x^a\partial_y^b\phi\|_\infty
 \le(\delta X')^{-a}(\delta Y')^{-b}$ for $a+b\le10$.
For $Z_0,Z_1,Z_2\ge1$ with $Z_0Z_1Z_2\ge1+X'/Y'$ and
positive finite point measures $\alpha_1,\alpha_2$ one has
\begin{equation}\label{kernel}
 \begin{split}
 \left|\iint \Delta_d\Phi(g_1,g_2)\,d\alpha_1(g_1)d\alpha_2(g_2)\right|
 &\preccurlyeq_\delta (X'/Y')^{1/2}Z_0^{1/4}\\
 &\quad{}\times
 \sqrt{\mathcal K_d(\alpha_1;Z_1,X')
              \mathcal K_d(\alpha_2;Z_2,1)} .
 \end{split}
\end{equation}
Here the parameters and their reciprocals are polynomially bounded
in $Y$ as in the application. Indeed take the trivial character
and Hecke index one in the cited theorem, using
$\theta\le1/4$ by Selberg's eigenvalue bound as in
\cite[\S6]{GMPP}. The two discrepancies in the majorant there
are nonnegative. Dropping their subtracted means and using the
pointwise bounds for the kernels gives \eqref{kernel} for these
positive measures. This is the external spectral input.

\subsection{Discrepancy of root progressions}

Let $D'=Y^{0.24}$, $K\le Y^{0.74}$, and $s^2$ be the largest
square divisor of $h$. Put $f_+(v)=\ind_{v>0} f(v^2)$ and
\[
   E_h(m)=\sum_{\substack{x\in\Z\\m\mid x^2+h}} f_+(x/P)
             -\rho_h(m)\frac{P I_f}{m}.
\]
We claim that for each $1\le h\le H$
\begin{equation}\label{rootestimate}
 \sum_{d\le D'}\left|\sum_{m:\,d\mid m}\psi(m/K) E_h(m)\right|
            \preccurlyeq s^{3/2}Y^{0.498}.
\end{equation}
For $K<P Y^{-0.001}$ use Poisson summation on every root class.
Otherwise put $P_1=P$, $P_2=K Y^{0.001}\ge P$.
Replacing the root mean by the same progression sum weighted by
$(P/P_2)f_+(x/P_2)$ incurs an error smaller than any fixed power
of $Y^{-1}$, since $P_2/m\gg Y^{0.001}$.
The two resulting sums are over integral positive definite matrices
\[
    Q=\begin{pmatrix}a&b\\b&c\end{pmatrix},\quad ac-b^2=h,\quad d\mid c
\]
with weights
\begin{equation}\label{weights}
       \psi(c/K)(P/P_i) f_+(b/P_i),\qquad i=1,2 .
\end{equation}
Indeed, take $b=x$, $c=m$ and $a=(x^2+h)/m$.

The associated point of the upper half-plane is
$z_Q=(b+i\sqrt h)/c$. A lift $g_Q$ may be chosen with
$g_Qg_Q^{\mathsf T}=Q/\sqrt h$, so
$z_{\tau Q\tau^{\mathsf T}}=\tau z_Q$.
In coordinates $x=b/c$, $y=\sqrt h/c$ one has
$dx\,dy/y^2=db\,dc/(c\sqrt h)$ in absolute value.
The two Haar integrals of \eqref{weights} agree exactly by changing
$b$ to $b/P_i$. Thus they cancel on subtracting the two full
discrepancies for each $d$.

Choose one representative in each $\SL(\Z)$-orbit with
$|b|\le c/2$ and $c\le 2\sqrt h$. These inequalities follow by
taking the shortest primitive vector last and translating the
first vector to reduce the cross term, so $c\le a$ and
$h\ge3c^2/4$. They also imply finiteness of this list. For each
representative $Q$ and left coset
$\Gamma_d\tau\in\Gamma_d\backslash\SL(\Z)$ with
$d\mid(\tau Q\tau^{\mathsf T})_{22}$ place mass
$|\operatorname{Stab}_{\SL(\Z)}(Q)|^{-1}$ at $\tau g_Q$.
Call the resulting measure $\alpha_d$. The divisibility condition
is invariant on the coset. Summation over $\Gamma_d$ now counts
each matrix once, since its preimages in the full group form a
coset of the full stabilizer. This convention includes forms with
extra automorphisms. The first measure in \eqref{kernel} is unit
mass $\delta_1$ at the identity.

Write $R_i=P_i/K$. In \eqref{weights} the first coordinate lies
between $R_i/(2\sqrt2)$ and $R_i$, and the second lies between
$\sqrt h/(2K)$ and $\sqrt h/K$. Make a fixed smooth partition in
the first coordinate into overlapping intervals
$[X',2X']$ with $X'\asymp R_i$, $X'\le R_i$. Take
$Y'=\sqrt h/(2K)$. After extracting $P/P_i$ and a fixed constant,
the chain rule gives all the required derivative bounds with a
fixed sufficiently small $\delta$. Also
$X'/Y'\asymp P_i/\sqrt h\to\infty$. Take
\[
  Z_1=D',\qquad Z_2=1+D'/\sqrt h,\qquad
  Z_0=1+\frac{2P_i}{D'(D'+\sqrt h)}.
\]
Their product is at least $1+2P_i/\sqrt h\ge1+X'/Y'$.
Apply \eqref{kernel} and Cauchy--Schwarz in $d$ to each piece
after cancellation of the full Haar means. Up to subpower losses
the bound per piece is
\begin{equation}\label{piece}
  \frac P{P_i}\left(\frac{P_i}{\sqrt h}\right)^{1/2}
        Z_0^{1/4}\sqrt{\mathcal K_1\mathcal K_2},
\end{equation}
where
\[
 \mathcal K_1=\sum_{d\le D'}\mathcal K_d(\delta_1;Z_1,X'),\qquad
 \mathcal K_2=\sum_{d\le D'}\mathcal K_d(\alpha_d;Z_2,1).
\]

\subsection{The two geometric bounds}

We prove
\begin{equation}\label{geom}
 \begin{split}
 \mathcal K_1&\preccurlyeq D'(1+R_i)+R_i^{-1}+Z_1,\\
 \mathcal K_2&\preccurlyeq s^3(D'\sqrt h+hZ_2).
 \end{split}
\end{equation}

For $\mathcal K_1$ group matrices
$\left(\begin{smallmatrix}a&b\\c&d'\end{smallmatrix}\right)$
in dyadic blocks where the maximum of
$|a|,|b|/X',|c|X',|d'|$ is comparable to $T\ll Z_1$.
Each weight is $O(1/T)$, and $T\gg1$ by determinant one.
When $c=0$, $a=d'=\pm1$ and the weighted count over levels is
$O(D'(1+R_i))$ per block. For $c\ne0$ the condition $d\mid c$
costs a divisor bound. The case $b=0$ then costs
$\preccurlyeq R_i^{-1}$. If $bc\ne0$ there are $O(T^2)$ pairs
$b,c$ and divisor-boundedly many factorizations $ad'=1+bc$
unless $bc=-1$. The latter gives $O(T)$ matrices. This proves
the first bound.

We record the local multiplicities for the second bound. The
square-root count at a prime power gives
\[
       \rho_h(m)\preccurlyeq \min(s,\sqrt{(h,m)}) .
\]
In fact, if $p^e\mid h$ there are $p^{\lfloor e/2\rfloor}$
roots modulo $p^e$. For $v_p(h)<e$ solutions require
$v_p(h)=2l$ and there are at most $4p^l$ roots by removing $p^l$
from the variable and solving a unit congruence.

A matrix $Q$ as above has $\preccurlyeq s$ projective zeros
of $ax^2+2bxy+cy^2$ modulo any $d\le D'$. Count primitive pairs
up to multiplication by units. At $p^e\Vert d$ remove the common
content $p^l$ of the three entries, with $l$ capped at $e$.
If $l=e$ there are at most $2p^e$ projective classes and
$p^{2e}\mid h$. Otherwise there are $p^l$ lifts per class from
modulus $p^{e-l}$. The new determinant is $h/p^{2l}$. A unit
diagonal entry forces the opposite coordinate to be a unit on a
zero, so completing the square in its affine chart gives at most
$4p^{\lfloor v_p(h)/2\rfloor-l}$ classes before lifting. If only
the off-diagonal entry is a unit, at odd $p$ the two coordinate
zeros are simple. At $2$ divide the polynomial by two and work on
both affine charts. Each derivative is odd, hence each class at
two has unique lifts until the last, free binary digit. Modulus
two itself gives at most three classes. Multiplying the bounds by
the Chinese remainder theorem gives the assertion.

To unfold $\mathcal K_2$, fix the second representative $Q_2$
and its coset $\Gamma_d\tau_2$. As the first coset and subgroup
element vary, $\tau_2^{-1}\gamma\tau_1$ runs through $\SL(\Z)$
once before the divisibility restriction. Thus the first form
becomes an arbitrary $Q_1$ in its orbit. Its stabilizer multiplicity
is cancelled by its mass. The second representative remains reduced
and its stabilizer weight is at most one. The lower row of $\tau_2$
modulo $d$, up to unit scaling, is a common projective zero of
$Q_1,Q_2$, since the two transformed lower-right entries vanish.
Distinct cosets have distinct projective rows, as is seen by
multiplying one matrix by the inverse of the other.
The kernel weight now depends on
\[
 \mathfrak u=\frac{|z_{Q_1}-z_{Q_2}|^2}
                  {4\,\Im z_{Q_1}\Im z_{Q_2}},
\]
the value of $u_1$ on the relative element. There are
$\preccurlyeq s\sqrt h$ reduced representatives by counting
$b_2\bmod c_2$. Hence $Q_1=Q_2$ costs
$\preccurlyeq s^2D'\sqrt h$.

For distinct matrices form the cross product
$\mathbf u=(a_1,b_1,c_1)\times(a_2,b_2,c_2)$ and put
\begin{equation}\label{quartic}
             \mathcal R=u_2^2-4u_1u_3 .
\end{equation}
At a common projective zero the vector $\mathbf u$ is proportional
modulo each prime power to $(x^2,2xy,y^2)$, since an outer
coordinate of the latter is a unit and one can eliminate that
coordinate in both equations. Thus $d\mid\mathcal R$. The two
forms cannot be proportional over the reals by equality of
determinants and positivity. If $\mathcal R=0$, their nonzero
cross product would be a real scalar multiple of
$(x^2,2xy,y^2)$ for some real nonzero pair. Both forms would then
vanish there, an impossibility. The coefficient $4$ in
\eqref{quartic} corrects the coefficient $2$ after
\cite[(4.1)]{forms}. For instance $(2,1,1),(1,0,1)$ both have
determinant one and the common zero $(1,2)$ modulo five. Their
cross product is $(1,-1,-1)$, giving $5$ in \eqref{quartic}
and $3$ with the printed coefficient.

The support $\mathfrak u\le Z_2^2$ forces $c_1\ll Z_2^2 c_2$
and bounds all entries by powers of $Y$. In particular the divisor
bound on $\mathcal R$ absorbs the entire level sum, leaving at
most $\preccurlyeq s$ projective choices. For a fixed $c_1$,
in each block
$k\le|b_1/c_1-b_2/c_2|<k+1$ there are
$\preccurlyeq s$ choices for $b_1$ by the root count.
The weight is at most
\[
    \frac{1}{\sqrt{1+\mathfrak u}}
       \ll \frac{\sqrt h}{(1+k)\sqrt{c_1c_2}} .
\]
For $k\ge1$ use the horizontal difference. For $k=0$ use
$1+\mathfrak u\ge(c_1+c_2)^2/(4c_1c_2)$ and $c_2\le2\sqrt h$.
Summation over $k$ costs a logarithm. Next
$\sum_{c_1\ll Z_2^2c_2}c_1^{-1/2}\ll Z_2\sqrt{c_2}$.
Including the reduced representatives gives
$\preccurlyeq s^3 h Z_2$, proving \eqref{geom}.

\subsection{Exponents and restoration of squarefreeness}

We have $Y^{-0.24}\le R_i\le Y^{0.001}$, so
$\mathcal K_1\preccurlyeq Y^{0.241}$. Write $B'=D'+\sqrt h$.
Equations \eqref{piece} and \eqref{geom} give
\[
 \preccurlyeq s^{3/2}P Y^{0.1205}
       P_i^{-1/2}(B')^{1/2}\left(1+\frac{2P_i}{D'B'}\right)^{1/4}.
\]
The expression decreases with $P_i$ and increases with $B'$,
as is apparent on taking fourth powers. Substitute $P_i=P$ and
$B'\le Y^{0.25+o(1)}$. The resulting exponent of $Y$ outside
$s^{3/2}$ is at most
$0.25+0.1205+0.125+0.0025+o(1)=0.498+o(1)$.
This proves \eqref{rootestimate}.

To return to \eqref{smooth}, take arbitrary outer phases at
$d_0\le2Y^{0.2302}$, set $m=d_0l$, and first compare the actual
sum with the root mean. The total over all $h\le H$ with
$s>Y^{0.0003}$ costs $\preccurlyeq HPY^{-0.0003}$.
Indeed there are $O(HY^{-0.0003})$ such shifts by summing square
multiples. The actual sum for each shift costs $\preccurlyeq P$
by counting divisors of $x^2+h$. For the mean use
\[
 \sum_{m\sim K}\rho_h(m)\preccurlyeq K,\qquad
 \sum_{h\le H}\rho_h(m)\preccurlyeq H .
\]
Both follow from $\rho_h(m)\preccurlyeq\sqrt{(h,m)}$ by expanding
over divisors $a$ of the fixed argument, with at most $2K/a$ or
$H/a$ positive multiples in the summation range.

For the other shifts expand $\mu^2(m)=\sum_{e^2\mid m}\mu(e)$.
For $e\le Y^{0.002}$ the least common multiple
$[d_0,e^2]\le2Y^{0.2342}<D'$ has divisor-bounded multiplicity
as $d_0,e$ vary. Thus \eqref{rootestimate} gives
$\preccurlyeq HY^{0.49845}$ in all. For larger $e$ the total
actual cost is at most
\[
 \preccurlyeq
 \sum_{Y^{0.002}<e\le\sqrt{2K}}
       (P/e^2+1)\sum_{h\le H}\rho_h(e^2)
 \preccurlyeq H(PY^{-0.002}+\sqrt K).
\]
Here $m$ and $d_0$ are divisors of $x^2+h$. For the root mean,
the second average root bound and counting multiples of $e^2$
give $\preccurlyeq HPY^{-0.002}$. All these errors are smaller
than $HP R^{-1/2}$ by fixed powers. With squarefree support now
restored, \eqref{zero} and \eqref{roottail} compare the root mean
to $b$ and give precisely \eqref{smooth}.

\section*{Verification and provenance}

Here is the finite inequality behind the transfer check. Given a finite
list of shifts, write $C_h$ for the prime count in a row and $A_h$ for
the sum of the lower weight on that row. Let $B_h$ and $J_h$ be any
two successive approximations. For arbitrary targets $T_h$ and $\delta>0$,
\[
 \delta\,\#\{h:C_h<T_h\}
 \le \sum_h |B_h-A_h|+\sum_h |J_h-B_h|
               +\sum_h (T_h+\delta-J_h)_+ .
\]
Indeed $A_h\le C_h$, so on a failed row the three terms on the
right dominate $T_h+\delta-A_h>\delta$. Each absolute difference
uses a single sign for the whole row. The formal specialization to
$3/100$ multiplies counts and approximations by $100$ and uses three
times the expected count as target. The difficulty is to bound the
resulting sums uniformly as the intervals grow.

The accompanying Lean~4 library proves the pointwise minorant for
integer outputs, uniqueness of the marked split, rational exponent
inequalities, several finite cell bounds and a finite reduction of the
$3/100$ estimate to signed discrepancy sums. It verifies the enlarged
frequency window and the omitted term in Appendix~\ref{factorable}.
It also proves the corrected
common-root divisibility and the nonvanishing of the resultant for distinct
positive definite forms of equal determinant. The formal checks of the
reported rational endpoints do not derive those endpoints from the integral.
The two full numerical evaluations use separate Python programs.
The analytic transfer, the integral evaluation and the external estimates
have not been proved in Lean.
Theorem~\ref{main} therefore has no complete machine-checked proof here.
The \href{https://github.com/quadwuas-code/sun-simultaneous-primes/tree/main/formal}{supplement}
lists the proved statements and the remaining obligations.

Sami Gashi initiated and directed the investigation of Sun's conjecture,
proposed studying cancellation among intermediate prime factors and
extending the method to other polynomials, and directed the subsequent
proof checks. OpenAI Codex was used extensively to develop the arguments,
search the literature, draft the text and write the verification code.
The text is primarily AI-generated. The results are presented for
independent mathematical review.

\end{document}